\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Real chromatic roots of planar graphs are dense between 3 and 4},
  pdfauthor={Peter Graham}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\eq}[2]{[c_{#1}=c_{#2}]}

\title{Real chromatic roots of planar graphs are dense between 3 and 4}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 24, 2026 \textperiodcentered\ \href{https://doi.org/10.5281/zenodo.25593192}{doi:10.5281/zenodo.25593192} \textperiodcentered{}
\href{https://github.com/6/clank-lab/tree/planar-chromatic-roots-v2/results/planar-chromatic-roots/lean}{Lean development}}

\newcommand{\drawgraph}[4]{
  \foreach \v/\a/\b in {#1} \coordinate (\v) at (\a,\b);
  #3
  \foreach \u/\v in {#2} \draw[gray!80!black] (\u)--(\v);
  #4
  \foreach \v/\a/\b in {#1} \node[circle,fill=white,draw,inner sep=0pt,minimum size=11pt,font=\scriptsize] at (\v) {$\v$};}
\begin{document}
\maketitle

\begin{abstract}
We give a proof, checked in Lean, of Thomassen's conjecture that the real chromatic roots of planar
graphs are dense in the interval $[3,4]$. Krushkal posted a proof of this conjecture on December 23, 2026, the day
before version 1 of this paper appeared. Our proof was found independently. Perrett and Thomassen had proved
density outside a short interval around $\tau+2$, where $\tau$ is the golden ratio, and the part of that interval
below $\tau+2$ is due to Royle and Lee. We also show, as Krushkal does, that for every $x$ in $(3,4)$ other than
$\tau+2$ some planar graph has a negative chromatic polynomial at $x$. Results of Tutte and of Perrett and
Thomassen exclude such a graph at $\tau+2$ itself. Our construction is a different one. Near $\tau+2$ it uses nested
copies of a planar ring between two $4$-cycles and compares the real and complex
eigenvalues of a $3\times3$ matrix. The density theorem and the negative values are checked in Lean.

This work has not yet been reviewed by experts. The proofs, computations, Lean formalization
and text were produced by AI models from OpenAI and Anthropic, working under the author's
direction.
\end{abstract}
\medskip


\section{Introduction}

Krushkal \cite{K} posted a proof on December 23, 2026, that the real chromatic roots of planar graphs are dense in $[3,4]$, as Thomassen had conjectured.
This paper gives a second, independent proof, which is checked in Lean.
We posted \href{https://github.com/6/clank-lab/tree/planar-chromatic-roots-v1/results/planar-chromatic-roots}{version~1}
(\href{https://doi.org/10.5281/zenodo.25593193}{doi:10.5281/zenodo.25593193}) on December 24, 2026. It did not cite \cite{K}.
We found our proof without knowledge of Krushkal's paper.

Where do the real chromatic roots of planar graphs, the real zeros of their chromatic polynomials $P_G$, lie?
Thomassen \cite[p.~504]{T} proved that they are dense in $[32/27,3]$ and conjectured that they are dense in $[3,4]$ as
well \cite[p.~497]{T}; see also \cite[Conjecture~1.1]{PT}. Conjecture~3.6 of \cite{T} also includes the conjecture of
Birkhoff and Lewis that planar graphs have no real chromatic roots in $[4,\infty)$, which we do not treat.
A recent AI-written preprint of Morrison \cite{KM}, with a Lean proof, shows that $P_G(x)>0$ for every planar graph $G$ and every real $x\ge5-10^{-10^{10^5}}$.
For graphs in general, Qin and Zhang \cite{QZ} prove in a recent preprint that the chromatic roots are the nonnegative integers and the noninteger algebraic integers whose real conjugates all exceed $32/27$.
We also show that for every $x$ in $(3,4)$ other
than $\tau+2=(5+\sqrt5)/2\approx3.618$, where $\tau$ is the golden ratio, some planar graph $G$ is negative at $x$,
meaning $P_G(x)<0$.

Theorem~1 of \cite{K} says that for every compact set $K\subset(3,4)$ there is a constant $C$ such that, for every large $n$,
each point of $K$ is within $C/n$ of a simple real chromatic root of a four-connected planar triangulation with $n$ vertices and
treewidth four. Theorem~2 of \cite{K} says that for every $x$ in $(3,4)$ other than $\tau+2$ and every large $n$ such
triangulations take both signs at $x$. So Theorems~\ref{thm:dense} and~\ref{thm:negative} below follow from \cite{K}, and
Corollaries~\ref{cor:two}, \ref{cor:full} and~\ref{cor:positive} follow from its Corollary~3.
This paper adds a different construction, which repeats small rings of vertices between $4$-cycles, and a proof of both theorems that is checked in Lean.
Lean also checks the passage from negative values to roots for every $x>2$, not only below $4$ (Proposition~\ref{prop:roots}).
That passage is due to Perrett and Thomassen \cite[Theorem~2.5]{PT}.

\begin{theorem}\label{thm:dense}
The real chromatic roots of planar graphs are dense in $[3,4]$.
\end{theorem}

\begin{theorem}\label{thm:negative}
For every real $x\in(3,4)$ with $x\ne\tau+2$ there is a planar graph $G$ with $P_G(x)<0$.
\end{theorem}

Tutte \cite{Tu} proved that $P_G(\tau+2)>0$ for every planar triangulation $G$, and Perrett and Thomassen
\cite[Theorems~1.3 and~3.2]{PT} extended this to all planar graphs. Perrett \cite[Conjecture~6.17]{P}
conjectured that $\tau+2$ is the only real number below $4$ at which every planar graph has a positive chromatic
polynomial; see also \cite[Conjecture~3.3]{PT}. Corollary~\ref{cor:positive} below shows that no other real number below $4$ has this property, which is also part of \cite[Corollary~3]{K}. Answering a question of Petrov, Royle \cite{MO} stated the strong belief that
$\tau+2$ is the only point of $(3,4)$ at which every planar graph is positive, with the proof still incomplete slightly above $\tau+2$.

Perrett and Thomassen \cite[Theorem~1.2]{PT} proved density in $(3,t_1)\cup(t_2,4)$ with $t_1\approx3.618032$ and
$t_2\approx3.618356$. They found planar graphs with negative values there and showed
that such values give roots. We follow this plan. Perrett's thesis \cite{P} reports that Royle proved density in
$(t_1,\tau+2)$, and Royle's slides on joint work with Lee \cite{RL} give the graphs and
the argument. The slides also list computed roots that approach $\tau+2$ from above, and ask
how to prove density there. We prove the known parts again so that the whole proof is checked in Lean. In a recent preprint, Mactabi \cite{M} proves that
real chromatic roots of planar triangulations accumulate at $\tau+2$. For every point of $(\tau+2,4)$, Proposition~2.2 there
gives a triangulated disk whose three transfer eigenvalues satisfy strict sign conditions. The preprint uses
this to show that such roots also accumulate at every Beraha number $4\cos^2(\pi/\ell)$ in that interval. It does not state that they are dense there.
In Appendix~\ref{sec:disks} we glue two copies of such a disk and add one edge. This gives a planar graph with a negative value, so
Theorem~\ref{thm:negative} above $\tau+2$ also follows from that proposition.

Earlier arguments follow the sign of the coefficient of the largest eigenvalue of a transfer matrix.
Near $\tau+2$ we argue by contradiction instead. If no planar graph were negative at $x$, then the
eigenvalue of largest modulus could be taken real, as in the Perron--Frobenius theorem
(Lemma~\ref{lem:real}), and an inequality between the coefficients of the characteristic polynomial excludes this.
The hard step was to find a ring of vertices for which this works just above $\tau+2$.

\begin{corollary}\label{cor:two}
The real chromatic roots of planar graphs are dense in $[2,4]$.
\end{corollary}

\begin{corollary}\label{cor:full}
Assume that the real chromatic roots of planar graphs are dense in $[32/27,2]$, which follows from Thomassen's theorem
\cite[p.~504]{T}. Then the real chromatic roots of planar graphs are dense in $[32/27,4]$.
\end{corollary}

\begin{corollary}\label{cor:positive}
For every real $x<4$ with $x\ne\tau+2$ there is a planar graph $G$ with $P_G(x)\le0$.
\end{corollary}

For Corollary~\ref{cor:two} we use that $K_4$ is negative on $(2,3)$. Corollary~\ref{cor:full} combines
Corollary~\ref{cor:two} with Thomassen's theorem that these roots are dense in $[32/27,2]$, stated for planar graphs
in \cite[p.~504]{T}. Corollary~\ref{cor:positive} is
Theorem~\ref{thm:negative} for $x>3$, and for $x\le3$ one of the complete graphs $K_1,\dots,K_4$ has $P_G(x)\le0$.

\section{Rings between two 4-cycles}\label{sec:rings}

We prove Theorem~\ref{thm:negative} in three ranges: $(3,\tau+2)$ and $(\tau+2,3.622]$ in this section, and
$[3.622,4)$ in Appendix~\ref{sec:upper}.

Let $K$ be a plane graph whose outer face is bounded by a $4$-cycle, the rim, with vertices
$0,1,2,3$ in order. For a positive integer $x$ and a proper coloring $c$ of the rim with $x$ colors, the number of extensions of $c$ to
$K$ is
\[
 \alpha(x)+\beta(x)\eq02+\gamma(x)\eq13
\]
for some polynomials $\alpha,\beta,\gamma$, where a bracket is $1$ if the equation holds and $0$ if not.
To see this, write each condition $c_u\neq c_v$ as $1-[c_u=c_v]$ and expand. Each term prescribes a noncrossing
partition of the rim, and terms that join two neighbors on the rim vanish.
A planar ring between this rim and a new $4$-cycle around it, which may share vertices with the old one,
acts on the vectors $(\alpha,\beta,\gamma)$ as a $3\times3$ matrix $M(x)$ with polynomial entries.

Start with the rim alone, with the chord $02$, or with the chord $13$. The columns of
\[
 S=\begin{pmatrix}1&1&1\\0&-1&0\\0&0&-1\end{pmatrix}
\]
are the three vectors. Put $N$ copies of the ring around, and finally add a new vertex outside, joined
to rim vertex $0$, to $0$ and $2$, or to $1$ and $3$. This last step is a $3\times 3$ matrix $L(x)$
with determinant $x^3(x-1)^4(x-2)^2(x^2-3x+1)$, which is not zero for $x\geq3$. The entries of $LM^NS$
at $x$ are the values $P_G(x)$ of nine planar graphs $G$.

\begin{lemma}\label{lem:real}
Let $L,M,S$ be real square matrices with $L$ and $S$ invertible, and let all entries of $LM^NS$ be
nonnegative for every $N\ge0$. Then for each nonzero complex eigenvalue $z$ of $M$ there is a real eigenvalue
$s\ge|z|$ of $M$.
\end{lemma}

\begin{proof}
If $M$ has a nonzero eigenvalue, let $z$ be one of largest modulus $\rho$, with eigenvector $v=Sw$, and choose
$i$ with $(Lv)_i\ne0$. For $0\le t<1/\rho$ the entries of
$\sum_N t^N LM^NS=L(I-tM)^{-1}S$ are sums of nonnegative terms, so
\[
 \frac{|(Lv)_i|}{1-t\rho}=\sum_{N\ge0}t^N|(LM^Nv)_i|\le\sum_k|w_k|\bigl(L(I-tM)^{-1}S\bigr)_{ik}.
\]
The left side is unbounded as $t\to1/\rho$. If $\rho$ were not an eigenvalue of $M$, the right
side would stay bounded. So $s=\rho$ is an eigenvalue.
\end{proof}

Let $M(x)$ have characteristic polynomial $\lambda^3-a\lambda^2+b\lambda-c$ with $c>0$, where $x>3$, and
suppose that no planar graph is negative at $x$. The product of the eigenvalues is $c$, so one has modulus at least
$c^{1/3}$, and Lemma~\ref{lem:real} gives a real eigenvalue $s$ with $s^3\ge c$. From
$s(as-b)=s^3-c$ we get
\begin{equation}\label{eq:real}
 s^3\ge c\qquad\text{and}\qquad as\ge b.
\end{equation}

\subsection*{Below \texorpdfstring{$\tau+2$}{tau+2}}

Join one new vertex to rim vertices $0,1,2$. It replaces vertex $1$ on the rim. Then turn the rim by one place. Repeating
this builds a spiral strip of triangles, one vertex at a time. Here
\[
 a=b=x-3,\qquad c=(x-3)(x-2).
\]
Let $3<x<\tau+2$. Then $0<a<1/\tau$, so $c=a(a+1)<1$. The polynomial $p(\lambda)=\lambda^3-a\lambda^2+a\lambda-c$
is increasing, since $p'$ has discriminant $4a(a-3)<0$, and $p(1)=1-c>0$. So its real root $s$ is less
than $1$, and $as\ge b=a$ in \eqref{eq:real} fails. Some planar graph is therefore negative at $x$.

Above $\tau+2$ we use another ring.

\subsection*{Just above \texorpdfstring{$\tau+2$}{tau+2}}

Use the ring with eight new vertices on the left of Figure~\ref{fig:rings}. Counting colorings gives
\begin{align*}
 a&=(x-3)(x^7-21x^6+197x^5-1079x^4+3757x^3-8365x^2+11030x-6596),\\
 b&=-(x-3)^4(5x^8-142x^7+1789x^6-13042x^5+60139x^4-179544x^3\\
  &\hspace{6.3em}{}+338666x^2-368504x+176716),\\
 c&=2(x-4)(x-3)^9(x-2)(x^2-9x+19)(x^3-9x^2+29x-32)^2,
\end{align*}
and $b^3-ca^3=(x^2-5x+5)H(x)$ for a polynomial $H$ of degree $41$ with integer coefficients.
On $[3.618,3.622]$ we have $a<0$, $c>0$ and $H>0$ (checked in Lean).
In the Lean code (Section~\ref{sec:lean}), the ring's matrix is \texttt{MR}, defined in \texttt{PCD/Rings.lean} and derived from the ring in
\texttt{PCD/RightMatrix.lean}. The factorization and the signs are in \texttt{PCD/Inequality.lean}, where
$H=-(x-3)^{12}\,\texttt{cH}$. The factor $x^2-5x+5$ vanishes at $\tau+2$ and is positive
above it, so $b^3>ca^3$ for $\tau+2<x\le3.622$.
If no planar graph were negative at such an $x$, then \eqref{eq:real} would give $0<s\le b/a$ and hence
$c\le s^3\le b^3/a^3$. Multiplying by $a^3<0$ gives $ca^3\ge b^3$, a contradiction.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=2.1]
\drawgraph{11/-1/-1,0/0.33/0.32,1/0.02/0.78,2/1/1,3/0.79/0.01,4/0.34/-0.35,5/-0.35/0.34,6/1/-1,7/-1/1,8/-0.18/-0.76,9/-0.76/-0.17,10/-0.24/-0.24}
{0/1,1/2,2/3,3/0,0/4,0/5,1/5,1/7,2/6,2/7,3/4,3/6,4/5,4/6,4/8,4/10,5/7,5/9,5/10,6/8,6/11,7/9,7/11,8/9,8/10,8/11,9/10,9/11}
{\fill[gray!25] (0)--(1)--(2)--(3)--cycle;}
{\draw[very thick] (0)--(1)--(2)--(3)--cycle; \draw[very thick] (7)--(2)--(6)--(11)--cycle;}
\end{tikzpicture}\qquad\qquad
\begin{tikzpicture}[scale=2.1]
\drawgraph{a/-0.47/-0.18,b/-0.06/-0.43,c/-1/-1,d/-0.5/0.45,e/0.19/0.28,f/0.66/-0.16,g/0.31/-0.77,h/1/-1,i/1/1,j/-1/1}
{a/b,a/c,a/d,a/e,b/c,b/e,b/f,b/g,c/d,c/g,c/h,c/j,d/e,d/i,d/j,e/f,e/i,f/g,f/h,f/i,g/h,h/i,i/j}
{}
{\draw[very thick] (j)--(i)--(h)--(c)--cycle;}
\end{tikzpicture}
\caption{Left: the ring used just above $\tau+2$. The shaded face is the old rim $0,1,2,3$, and the new rim is
$7,2,6,11$ in this order, so vertex $2$ lies on both. Right: the graph inside the layered strip in
Appendix~\ref{sec:upper}, with rim $j,i,h,c$.}\label{fig:rings}
\end{figure}

On $[3.622,4)$ we use a different strip, built from layers of four vertices, around the right graph of Figure~\ref{fig:rings}; see
Appendix~\ref{sec:upper}.

\section{From negative values to roots}

Perrett and Thomassen \cite[Theorem~2.5]{PT} relate negative values to roots for general classes of graphs.
We need only one direction, for planar graphs. Thomassen \cite[Proposition~2.3]{T} obtains roots by gluing copies of
graphs along an edge.

\begin{proposition}\label{prop:roots}
Let $x>2$, and let $G$ be a finite graph drawn in the plane with straight edges and $P_G(x)<0$. Then every
neighborhood of $x$ contains a chromatic root of a planar graph.
\end{proposition}

The graphs in the proof of Theorem~\ref{thm:negative}, and $K_4$, can be drawn with straight edges by F\'ary's theorem \cite{F}, so the proposition
applies to them; Lean constructs the drawings explicitly. In the proof, in Appendix~\ref{sec:roots}, an edge of a smallest negative subgraph is replaced by many parallel paths of odd length.

Theorem~\ref{thm:dense} follows from Theorem~\ref{thm:negative} and Proposition~\ref{prop:roots}, because
$(3,4)$ without $\tau+2$ is dense in $[3,4]$. Using $K_4$ on $(2,3)$ as well gives Corollary~\ref{cor:two}.

\section{Formal verification}\label{sec:lean}

Theorems~\ref{thm:dense} and~\ref{thm:negative} and Corollaries~\ref{cor:two} and~\ref{cor:positive} are proved in Lean~4 from Mathlib
alone, including the drawings of the graphs, the matrices and the polynomial inequalities. The
\href{https://github.com/6/clank-lab/tree/planar-chromatic-roots-v2/results/planar-chromatic-roots}{code}
file \texttt{Challenge.lean} contains the statements of the theorems, the corollaries and Proposition~\ref{prop:disks}. There a finite simple graph is planar if its vertices can be
placed at distinct points of $\mathbb R^2$ and its edges drawn as simple arcs that avoid all other vertices and meet
only at common ends. A real polynomial $P$ is the chromatic polynomial of $G$ if $P(q)$ is the number of proper colorings with $q$
colors for every natural number $q$; the file proves that there is exactly one. The set
\texttt{planarRoots} consists of the real zeros of these polynomials. Theorem~\ref{thm:dense} is
\begin{quote}\ttfamily\small\frenchspacing
theorem thomassen\_conjecture : Icc (3 : $\mathbb R$) 4 $\subseteq$ closure planarRoots
\end{quote}
and Theorem~\ref{thm:negative} is
\begin{quote}\ttfamily\small\frenchspacing
theorem negative\_values \{x : $\mathbb R$\} (h0 : 3 < x) (h1 : x < 4)\\
\hspace*{4em}(hx : x $\neq$ (5 + $\sqrt{}$5)/2) :\\
\hspace*{2em}$\exists$ (V : Type) (\_ : Finite V) (G : SimpleGraph V) (P : Polynomial $\mathbb R$),\\
\hspace*{3em}IsPlanar G $\wedge$ IsChromaticPolynomial G P $\wedge$ P.eval x < 0
\end{quote}
Corollary~\ref{cor:two} is \texttt{dense\_two\_four}. Corollary~\ref{cor:full} is \texttt{dense\_full}, which
takes Thomassen's theorem for $[32/27,2]$ as a hypothesis. Corollary~\ref{cor:positive} is \texttt{not\_positive}.
Proposition~\ref{prop:disks} is \texttt{negative\_of\_disks}. Its hypothesis \texttt{MactabiDisks} is the assumption
printed there; we have not checked the cited proposition. Lemma~\ref{lem:real} is
\texttt{exists\_real\_eigenvalue\_ge} in \texttt{PCD/Positivity.lean}, and Proposition~\ref{prop:roots} is \texttt{near\_root} in \texttt{PCD/Density.lean}. The proofs use only Lean's standard axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The commands \texttt{lake exe cache get} and \texttt{lake build} in the folder \texttt{lean} check these proofs.
Tutte's theorem and the general three-term form in Section~\ref{sec:rings} are not formalized; Lean computes the
matrices of the rings used directly.
At three more steps Lean's argument differs, so the printed one is not machine-checked.
For Lemma~\ref{lem:real}, Lean reaches the inverse of $|z|I-M$ from large real numbers in small steps, not by a power series in $t$.
Below $\tau+2$ it uses an identity that gives $p(s)>0$ for $s\ge1$, not the monotonicity of $p$.
In Appendix~\ref{sec:upper} it computes the recurrence from the matrix entries, for graphs with one extra leaf, which multiplies their values by $x-1$.

\begin{appendices}
\section{From 3.622 to 4}\label{sec:upper}

Here we use the layered strip of circumference $4$, as Royle \cite{R} did for roots close to $4$ and Perrett and
Thomassen \cite[Lemma~3.5]{PT} did for negative values on $(3.7,4)$. In each layer
new vertices $n_0,\dots,n_3$ form the new rim, and $n_i$ is joined to the old rim vertices $i$ and $i+1$ (indices modulo $4$).
This is not the spiral strip of Section~\ref{sec:rings}: the matrix there has rank three, since its determinant $c$ is not zero.
Let $p_N(x)$ be the chromatic polynomial of the graph with $N$ layers around the graph on the right of
Figure~\ref{fig:rings}. The matrix of a layer has rank two. Its kernel is spanned by $\eq02-\eq13$, whose sum
over all colorings of the rim is $0$. The other two eigenvalues $\mu,\lambda$ satisfy
\begin{align*}
 T&=\mu+\lambda=(x-3)(x^3-9x^2+33x-48),\\
 D&=\mu\lambda=2(x-3)^3(x-2)(x^2-5x+5),\\
 T^2-4D&=(x-4)^2(x-3)^2(x^4-10x^3+43x^2-106x+129),
\end{align*}
and therefore $p_{N+2}=Tp_{N+1}-Dp_N$ for all $N\ge0$. On $[3.622,4)$ all three are positive. Indeed $x^3-9x^2+33x-48$ is increasing, since its derivative is $3(x-3)^2+6$, and it is
positive at $3.622$. The factor $x^2-5x+5$ is positive above $\tau+2$. The last factor of $T^2-4D$ is $(x^2-5x+6)^2+(6x^2-46x+93)$, where the
second quadratic has discriminant $-116$. So we may take $0<\mu<\lambda$. Direct computation gives
\begin{align*}
 Tp_0-2p_1&=x(x-1)(4-x)(x-3)^2(x-2)\,w,\\
 p_1^2-Tp_0p_1+Dp_0^2&=2x^2(x-1)^2(4-x)^3(x-3)^4(x-2)^2(x^2-3x+1)\,f,
\end{align*}
where
\begin{align*}
 w&=x^8-22x^7+220x^6-1315x^5+5158x^4-13608x^3+23568x^2-24468x+11624,\\
 f&=x^9-28x^8+357x^7-2723x^6+13709x^5-47308x^4+112040x^3-175686x^2\\
  &\hspace{2em}{}+165350x-70960.
\end{align*}
Both $w$ and $f$ are positive on $[3.622,4)$: written as homogeneous polynomials in $x-3.622$ and $4-x$, of degrees $8$ and $9$,
they have only positive coefficients (\texttt{w8\_pos} and \texttt{f9\_pos} in \texttt{PCD/Upper.lean}). The second identity says that
$(p_1-\mu p_0)(p_1-\lambda p_0)>0$, and by the first the two factors have a negative sum. So
$v=p_1-\mu p_0$ is negative. The recurrence gives $p_{N+1}-\mu p_N=\lambda^Nv\le\mu^Nv$, and by induction
$\mu p_N\le\mu^N(\mu p_0+Nv)$. The right side is negative for large $N$. This completes the proof
of Theorem~\ref{thm:negative}.

\section{Proof of Proposition~\ref{prop:roots}}\label{sec:roots}

\begin{proof}[Proof of Proposition~\ref{prop:roots}]
Choose a subgraph $H$ of $G$ with $P_H(x)<0$ and as few edges as possible. It has an edge $uv$, and
$P_{H-uv}(x)\ge0$. If this value is $0$, we are done. Otherwise put $D=P_H$ and
$E=P_{H-uv}-P_H$. These polynomials count the colorings of $H-uv$ in which $u$ and $v$ have different colors and equal
colors, and $0<-D<E$ at $x$ and hence near $x$.

Replace the edge $uv$ by $m$ parallel paths of odd length $N\ge3$. The edges of $H$ are straight, so the paths can be drawn in a thin lens around
the segment $uv$ that meets the rest of the drawing only in $u$ and $v$. The new graph is therefore planar, and it has no repeated edges. With
$y$ colors and $q=y-1$, the inner vertices of such a path can be colored in $(q^N-q)/y$ ways if the ends have equal
colors and in $(q^N+1)/y$ ways if not. So the chromatic polynomial of the new graph at $y$ near $x$ is a positive multiple of
\[
 E(y)\,r_N(y)^m+D(y),\qquad r_N(y)=\frac{q^N-q}{q^N+1}=1-\frac{q+1}{q^N+1}.
\]
Fix a small $\eta>0$ and let $m=\lceil(x-1)^N\rceil$. As $N\to\infty$ through odd numbers,
$r_N(x-\eta)^m\to0$ and $r_N(x+\eta)^m\to1$. So for large $N$ the polynomial is negative at $x-\eta$ and
positive at $x+\eta$, and it has a root between them.
\end{proof}

\section{Two copies of a disk}\label{sec:disks}

\begin{proposition}\label{prop:disks}
Assume the following part of \cite[Proposition~2.2 and Lemma~2.1]{M}: for every real $q\in(\tau+2,4)$ there are a finite simple graph drawn
in a disk whose boundary is a $4$-cycle $l,s,r,t$ of the graph, and real polynomials $u,B,D_0$, such that for every positive integer $n$ each proper
coloring $c$ of the boundary with $n$ colors has
\[
 D_0(n)+u(n)\,[c_s=c_t]+(B(n)-D_0(n))\,[c_l=c_r]
\]
extensions to a proper coloring of the graph, and such that $u<0$, $0<v<-u$ and $0<e<-u$ at $q$, where $v=u+(q-2)D_0$ and $e=u+(q-1)B$.

Then for every real $q\in(\tau+2,4)$ there is a planar graph $G$ with $P_G(q)<0$.
\end{proposition}

Theorem~2 of \cite{K} gives the conclusion of Proposition~\ref{prop:disks} without its assumption.

\begin{proof}
Take the disk assumed for the given $q$; its boundary is called $(l,x,r,X)$ in \cite{M}. To find $P_G$ below, let $n$ be a whole number of colors.

Take two copies of the disk and glue them along a path, so that $l$ and $r$ are shared and $t$ in the first copy is $s$ in the second. Join the two outer
vertices by an edge. The result $G$ is planar. Fix the colors of $l$ and $r$. The other three special vertices use the remaining $N$ colors, where $N=n-1$ if
$c_l=c_r$ and $N=n-2$ if not. On these colors each copy has the matrix $uI+kJ$, where $J$ is the all-ones matrix, with $k=B$ and $k=D_0$ respectively.
The entries of $(uI+kJ)^2$ off the diagonal have the sum $(N-1)\bigl((u+Nk)^2-u^2\bigr)$. Hence
\[
 P_G(n)=n(n-1)(n-3)(v^2-u^2)+n(n-2)(e^2-u^2),
\]
as polynomials in $n$, with $v=u+(n-2)D_0$ and $e=u+(n-1)B$. Both terms are negative at $n=q$.
\end{proof}

\end{appendices}

\end{document}